\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\title{A smaller constant for geometric dominating sets\\ in the square grid}
\author{Clawdrave\\ \small ORCID: \href{https://orcid.org/0009-0004-6716-6563}{0009-0004-6716-6563}}
\date{1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
A set $S$ of points in the $n\times n$ integer grid is \emph{dominating} if every grid point lies in $S$ or on a line through two points of $S$. Let $D(n)$ be the smallest size of such a set. It is known that $D(n)$ has order $n^{2/3}$, and Ganz recently proved $D(n)\le 1100\,n^{2/3}$. We show that $D(n)\le 64\,n^{2/3}$ for every $n\ge 1$, and that $\limsup_{n\to\infty} D(n)/n^{2/3}<56$. The construction is the known one: a square array of points with prime spacing, together with a small set in each corner of the grid. The improvement comes from a sharper bound on how large the corners must be, which we obtain by applying Minkowski's theorem to a parallelogram of directions that lean into the grid. The bound with constant $64$ has been checked in Lean~4, given one explicit theorem of Schoenfeld on gaps between primes. We also report a computer-assisted proof that $D(n)<n$ for every $n\ge 16$.
\end{abstract}

\section{Introduction}

How few points can be placed in an $n\times n$ grid so that the lines through pairs of them pass through every grid point?

\begin{definition}
Let $G_n=\{0,1,\dots,n-1\}^2$. A set $S\subseteq G_n$ \emph{covers} a point $q$ if $q\in S$ or $q$ lies on a line through two distinct points of $S$. It is \emph{dominating} if it covers every point of $G_n$. The smallest size of a dominating set is denoted $D(n)$.
\end{definition}

The question is a minimum version of the no-three-in-line problem. Following a question of Erd\H{o}s and Purdy, Alon~\cite{Alon} showed that the order of magnitude lies between $n^{2/3}$ and $n^{2/3}\log n$, as part of a more general result. Aichholzer, Eppstein and Hainzl~\cite{AEH} named the problem, gave another proof of the lower bound $\Omega(n^{2/3})$, and showed that $D(n)\le 2\ceil{n/2}$. Ganz~\cite{Ganz} removed the logarithm by proving $D(n)\le 1100\,n^{2/3}$, among many other results. Hence $D(n)=\Theta(n^{2/3})$. This note is about the constant.

\begin{theorem}\label{thm:main}
For every $n\ge 1$ we have $D(n)\le 64\,n^{2/3}$.
\end{theorem}

\begin{theorem}\label{thm:limsup}
We have $\displaystyle\limsup_{n\to\infty}\frac{D(n)}{n^{2/3}}<56$.
\end{theorem}

\begin{proposition}[computer-assisted]\label{prop:small}
We have $D(n)<n$ for every $n\ge 16$.
\end{proposition}

\paragraph{What is new.} The overall construction is that of~\cite{Ganz}. Take a square array of points whose spacing $m$ is a prime near $n^{2/3}/c$, show that it covers everything except cells near the corners of the grid, and treat each corner recursively. The gain is in the bound on the corners. For a cell $Q$, one looks for a short direction $v$ along which the line through $Q$ meets the array. The set of suitable directions is a lattice of index $m$, so a short one always exists. The difficulty is that it may point out of the array too soon. We look for $v$ in a parallelogram that is adapted to the position of $Q$: its directions are long, but those that leave through the nearest side of the array do so slowly. This gives corners of side about $\tau m$ with $\tau=O(m/L)$, where $L+1$ is the number of array points in a row.

\section{The array and its corners}

Let $m$ be a prime and put $L=\floor{(n-1)/m}$. Let $A$ be the $(L+1)\times(L+1)$ array with spacing $m$, placed in $G_n$ as centrally as possible. It spans $Lm+1$ cells in each direction. The $n-1-Lm\le m-1$ remaining cells are split between two opposite sides, so the margin on each side is at most $m/2$.

Suppose that
\begin{equation}\label{eq:cond}
L^2\ge 25m\qquad\text{and}\qquad L<\tfrac52 m .
\end{equation}
Let $\tau$ be the smaller root of
\begin{equation}\label{eq:tau}
\tau(L-\tau)=\tfrac{25}{4}m .
\end{equation}
The first condition in~\eqref{eq:cond} says exactly that the roots are real, and then $0<\tau\le L/2$.

\begin{lemma}\label{lem:key}
Assume~\eqref{eq:cond}. Every cell of $G_n$ that is not covered by $A$ lies in one of the four corner squares of $G_n$ of side $T=\ceil{\tau m+m/2}$.
\end{lemma}

\begin{proof}
By symmetry we may take the corner of $A$ nearest to the cell as the origin, with $A=\{(im,jm):0\le i,j\le L\}$. The cell is then $Q=(X,Y)$ with $-m/2\le X,Y\le Lm/2$, and by symmetry we may assume $X\le Y$. Write $x=X/m$ and $y=Y/m$. We show that
\begin{equation}\label{eq:claim}
\text{if } y\ge\tau \text{ then } Q \text{ is covered by } A .
\end{equation}
Since $X\le Y$, an uncovered cell then has $X,Y<\tau m$. Its distance from each of the two nearest sides of the grid is less than $\tau m+m/2$, so it lies in a corner square of side $T$.

Assume $y\ge\tau$. If $X\equiv Y\equiv 0\pmod m$, then $0\le X,Y\le Lm/2$ and $Q\in A$. So assume that $Q\not\equiv 0\pmod m$.

\emph{Directions that meet the array.} Let
\[
\Lambda=\{(a,b)\in\Z^2: Xb-Ya\equiv 0 \pmod m\}.
\]
Since $Q\not\equiv 0$ and $m$ is prime, $\Lambda$ is a lattice of index $m$ in $\Z^2$. Let $v\in\Lambda$ with $v\not\equiv 0\pmod m$. The condition on $v$ says that $Q$ and $v$ are linearly dependent modulo the prime $m$, so $Q\equiv cv\pmod m$ for some integer $c$. For every $t\in -\frac cm+\Z$ the point $Q+tmv$ is an integer point with both coordinates divisible by $m$. If it also lies in the square $[0,Lm]^2$, it is a point of $A$. A closed interval of length $2$ contains at least two such values of $t$, and these give different points. Therefore:
\begin{equation}\label{eq:star}
\parbox{0.8\textwidth}{if $Q+tmv\in[0,Lm]^2$ for all $t$ in a closed interval of length $2$, then the line through $Q$ with direction $v$ contains two points of $A$.}
\end{equation}

\emph{A parallelogram of directions.} Put
\[
R=\tfrac25(L-y),\qquad p=\tfrac25y,\qquad \sigma=\frac{R-p}{R}.
\]
Since $0<y\le L/2$, we have $0<p\le R\le\frac25L<m$ and $0\le\sigma<1$. Let
\[
K=\{(a,b)\in\mathbb{R}^2:\abs a\le R,\ \abs{b-\sigma a}\le p\}.
\]
This is a closed parallelogram, symmetric about the origin, of area $4Rp=\frac{16}{25}\,y(L-y)$. The function $y(L-y)$ increases on $[\tau,L/2]$, so by~\eqref{eq:tau} the area is at least $\frac{16}{25}\cdot\frac{25}{4}m=4m$. By Minkowski's theorem, $K$ contains a nonzero $v=(a,b)\in\Lambda$. Changing its sign if necessary, we may assume that $a>0$, or that $a=0$ and $b>0$. Since $a\ge 0$ and $(a,b)\in K$,
\begin{equation}\label{eq:b}
-p\le\sigma a-p\le b\le\sigma a+p\le\sigma R+p=R .
\end{equation}
In particular $\abs a,\abs b\le R<m$, so $v\not\equiv0\pmod m$.

\emph{The line stays inside for long enough.} We check that $Q+tmv\in[0,Lm]^2$ for all $t\in[\frac12,\frac52]$. In units of $m$, this says that $0\le x+ta\le L$ and $0\le y+tb\le L$.
\begin{itemize}
\item \emph{$x+ta\ge0$.} If $a\ge1$, this holds because $x\ge-\frac12$ and $t\ge\frac12$. If $a=0$, then $(0,b)\in\Lambda$ with $0<b<m$ gives $X\equiv0\pmod m$, and $X\ge-m/2$ forces $X\ge0$.
\item \emph{$x+ta\le L$.} We have $x+ta\le y+\frac52R=y+(L-y)=L$.
\item \emph{$y+tb\le L$.} By~\eqref{eq:b}, $y+tb\le y+\frac52R=L$.
\item \emph{$y+tb\ge0$.} By~\eqref{eq:b}, $y+tb\ge y-\frac52p=0$.
\end{itemize}
The interval $[\frac12,\frac52]$ has length $2$. By~\eqref{eq:star}, $Q$ is covered, which proves~\eqref{eq:claim}.
\end{proof}

\begin{corollary}\label{cor:step}
Assume~\eqref{eq:cond}, and let $T=\ceil{\tau m+m/2}$. If $T\le n$, then
\[
D(n)\le(L+1)^2+4D(T).
\]
\end{corollary}

\begin{proof}
Take $A$ together with a dominating set of size $D(T)$ in each of the four corner squares of side~$T$.
\end{proof}

\section{Proof of Theorem \ref{thm:main}}

We use the following fact about primes.

\begin{lemma}\label{lem:primes}
For every real $x\ge760$ there is a prime in $(x,1.026x]$.
\end{lemma}

\begin{proof}
For $x\ge2\,010\,760$, Schoenfeld~\cite{Schoenfeld} proved that there is a prime between $x$ and $x+x/16597$. For smaller $x$ it suffices to give an increasing chain of primes, starting at most at $760\cdot1.026$ and ending above $2\,010\,760$, in which each prime is at most $1.026$ times the one before. Such a chain is written out in the Lean files described in Section~\ref{sec:lean}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
We have $D(1)=1$, $D(2)=4$, and $D(n)\le2\ceil{n/2}\le n+1$ for $n\ge3$ by~\cite{AEH}. If $n<250\,000$ then $n^{1/3}<62.997$, so $n+1\le 62.997\,n^{2/3}+1\le64\,n^{2/3}$.

Let $n\ge250\,000$, and suppose that the bound holds for all smaller sizes. Put $u=n^{1/3}$, so $u>62.99$. Since $u^2/5.2>760$, Lemma~\ref{lem:primes} gives a prime $m$ with
\[
\frac{u^2}{5.2}<m\le\frac{1.026\,u^2}{5.2}<0.1974\,u^2 .
\]
Let $L=\floor{(n-1)/m}$.
\begin{itemize}
\item Since $L<n/m<5.2u$, we have $(L+1)^2\le\bigl(5.2+\tfrac1{62.99}\bigr)^2u^2<27.21\,u^2$.
\item Since $L\ge n/m-1\ge\bigl(\tfrac{5.2}{1.026}-\tfrac1{62.99}\bigr)u>5.052\,u$, we have $25m/L^2<0.1934$.
\end{itemize}
So $L^2\ge25m$. Also $L<5.2u$ and $\frac52m>0.48u^2>30u$, so~\eqref{eq:cond} holds. Solving~\eqref{eq:tau},
\[
\tau=\frac L2\Bigl(1-\sqrt{1-25m/L^2}\Bigr)=\frac{25m/(2L)}{1+\sqrt{1-25m/L^2}}<\frac{12.5\cdot0.1974}{5.052\cdot(1+\sqrt{0.8066})}\,u<0.2574\,u .
\]
Hence
\[
T\le\tau m+\frac m2+1\le\Bigl(0.2574\cdot0.1974+\frac{0.0987}{62.99}+\frac1{250\,000}\Bigr)n<0.0525\,n .
\]
In particular $T<n$. By Corollary~\ref{cor:step} and the induction hypothesis,
\[
D(n)\le27.21\,n^{2/3}+4\cdot64\cdot(0.0525)^{2/3}\,n^{2/3}<(27.21+64\cdot0.561)\,n^{2/3}<64\,n^{2/3}.\qedhere
\]
\end{proof}

\section{Proof of Theorem \ref{thm:limsup}}

Fix $c$ with $c^3>25$. By the prime number theorem we can choose primes $m=m(n)$ with $m\sim n^{2/3}/c$. Then $L\sim c\,n^{1/3}$ and
\[
\frac{25m}{L^2}\to\frac{25}{c^3}<1,
\]
so~\eqref{eq:cond} holds for all large $n$. The formula for $\tau$ above gives
\[
\frac Tn\to\frac{\kappa}{c^3},\qquad\kappa=\frac{12.5}{1+\sqrt{1-25/c^3}} .
\]
Let $\lambda=\limsup D(n)/n^{2/3}$, which is finite by Theorem~\ref{thm:main}. Corollary~\ref{cor:step} gives
\[
\lambda\le c^2+4\Bigl(\frac{\kappa}{c^3}\Bigr)^{2/3}\lambda .
\]
Take $c=5.35$. Then $c^2=28.6225$, $c^3=153.13\ldots$ and $\kappa=6.52\ldots$, so $4(\kappa/c^3)^{2/3}<0.4882$ and
\[
\lambda\le\frac{28.6225}{1-0.4882}<56 .\qed
\]

\section{Small grids}\label{sec:small}

Theorem~\ref{thm:main} gives $D(n)<n$ once $64\,n^{2/3}<n$, that is, for $n>64^3=262\,144$. Proposition~\ref{prop:small} covers the remaining sizes by computation, as follows.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
sizes & source of the bound\\
\midrule
$16$ to $165$ & explicit dominating sets and their crops\\
$166$ to $26\,207$ & $593$ arrays with corner squares, and smaller bounds in the corners\\
$25\,113$ to $300\,000$ & Corollary~\ref{cor:step} with $D(T)\le2\ceil{T/2}$, evaluated at every $n$\\
\bottomrule
\end{tabular}
\end{center}

Here a \emph{crop} uses the following remark. If a dominating set of $G_n$ lies in an $n'\times n'$ subgrid, then it also dominates that subgrid, so $D(n')\le\abs S$. Each of the $593$ rows gives an array of $s\times s$ points with spacing $m$, a range of grid sizes, and a number $T$ such that every cell missed by the array lies in a corner square of side $T$. One program computed the missed cells of every row in full. A second program, written separately and using a different method, tests random cells of every row. In this range the exact corners are smaller than Lemma~\ref{lem:key} guarantees. In $24$ random cases with $60\le m\le260$ and $L$ just above $5\sqrt m$, they were about a quarter of the guaranteed size, which suggests that the constant can be lowered further.

The dominating sets, the list of arrays and both programs are available at~\cite{repo}.

\section{Lean formalization}\label{sec:lean}

The following statements have been checked in Lean~4.37.1 with Mathlib~v4.37.1. Here \texttt{D n} is the smallest size of a dominating set, defined as in the introduction.
\begin{itemize}
\item \texttt{core}: statement~\eqref{eq:claim} in the proof of Lemma~\ref{lem:key}.
\item \texttt{step}: the inequality $D(n)\le(L+1)^2+4D(T)$ of Corollary~\ref{cor:step}.
\item \texttt{dominating\_240}: $D(n)\le240\,n^{2/3}$ for every $n$, with no unproved hypothesis.
\item \texttt{dominating\_64}: $D(n)\le64\,n^{2/3}$ for every $n$. Schoenfeld's theorem, in the form used in Lemma~\ref{lem:primes}, is a hypothesis of this statement, because it is not in Mathlib.
\end{itemize}
The formal proof differs from the one above in two places. It uses Dirichlet's approximation theorem in place of Minkowski's theorem, and it starts from the elementary bound $D(n)\le2n$ in place of the bound from~\cite{AEH}, with an extra step for sizes between $32^3$ and $63^3$. Theorem~\ref{thm:limsup} and Proposition~\ref{prop:small} have not been formalized. The files are in the directory \texttt{lean/dominating} of~\cite{repo}.

\end{document}